\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,mathtools,microtype}
\usepackage[margin=29mm,top=26mm,bottom=26mm,headheight=14pt]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{HTML}{14506B}
\definecolor{hold}{HTML}{853916}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Integers without two close divisors},pdfauthor={Scott Leibrand},
 pdfsubject={The order of the exceptional set in the Erdos divisor problem}}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo15\fi
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}

\newcommand{\dd}{\mathop{}\!\mathrm d}
\newcommand{\one}{\mathbf 1}
\newcommand{\Pois}{\mathrm{Pois}}

\newcommand{\code}[1]{\texttt{\small\detokenize{#1}}}
\newcommand{\e}{\mathrm e}
\newcommand{\half}{\tfrac12}

\newcommand{\floor}[1]{\lfloor #1\rfloor}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\small\color{hold}\bfseries PREPRINT\enspace$\cdot$\enspace 30 DECEMBER 2026}\\[12pt]
{\LARGE\bfseries Integers without two close divisors}\\[8pt]
{\large The order of the exceptional set in the Erd\H os divisor problem}\\[14pt]
{\small Mathematical research, proofs, Lean formalization and writing by\\
\textbf{OpenAI Codex (GPT-6.3 Astra)}\\[3pt]
Research direction, coordination and responsibility by \textbf{Scott Leibrand}}
\end{center}
\begin{abstract}
Fix $A>1$. How often are the divisors of an integer spaced at least a
factor $A$ apart? We prove matching bounds of order
$x(\log x)^{-\beta}(\log\log x)^{-3/2}$ up to $x$, where
$\beta=1-(1+\log\log 3)/\log 3$. Keraitis obtained the exponent of $\log x$ for all fixed $A$. We determine the
remaining factor up to constants. This factor comes from
a centered Poisson walk constrained both along its path and at its
endpoint. For the upper bound we track the length and second moment
of a set of signed sums. A comparison with a penalized discrete walk
allows those sums to overlap. Disjoint intervals from jumps of
Chebyshev's function transfer the estimate to primes. A weighted
count of prime extensions gives the lower bound.
\end{abstract}

\section{The question}
Write $1=d_1<\dots<d_{\tau(n)}=n$ for the divisors of $n$, with just
one entry for $n=1$. Let $R_A(x)$ count $n\le x$ with
$d_{i+1}\ge A d_i$ for every $i$. For example, $8$ counts at $A=2$
and $15$ does not, since $3$ and $5$ divide $15$.

Maier and Tenenbaum \cite{MT} resolved the density-one question of
Erd\H os. Almost all integers have two close divisors. For the size of
the exceptional set the reference point is Stef's 1992 dissertation
\cite[Theorems 2 and 3, pp.~2, 6]{Stef}. Put
\[
 L=\log x,\; T=\log L,\; g=\log 3,\; b=1/g,\;
 a=(\log g)/g,\; \beta=1-b-a=0.00415475\ldots .
\]
For the count $V_2(x)$ defined using $d_{i+1}>2d_i$, Stef obtained,
with positive constants,
\[
 x L^{-\beta}\exp(-c_1\sqrt{T\log T}) \ll V_2(x)
 \ll x\exp(-c_2\sqrt T).
\]
Tenenbaum's survey \cite[eqs.~(5), (8)]{Ten} uses the strict forbidden
ratio $d'<2d$. The two counts can differ. Removing the entire power of
two from an integer counted by $R_2$ leaves an odd integer counted by
$V_2$. Hence $V_2(x)\le R_2(x)\le\sum_{k\ge0}V_2(x/2^k)$, which
preserves these bounds after adjusting constants.

Keraitis \cite[Theorem 1]{Ker} obtained the exact logarithmic exponent
for every fixed $A>1$, including the upper bound $R_A(x)\ll_A x L^{-\beta}$.
The question here is the order of the remaining factor.

\begin{theorem}[Matching order]\label{thm}
For every fixed real $A>1$, as $x\to\infty$,
\[
 \boxed{\displaystyle R_A(x)\asymp_A
 \frac{x}{(\log x)^\beta(\log\log x)^{3/2}}.}
\]
The same order holds if equality of the ratio to $A$ is forbidden.
\end{theorem}

For the last assertion sandwich the latter count between $R_{A+1}$ and
$R_A$. Natural cutoffs suffice since replacing $x$ by $\floor{x}$ leaves
the displayed scale asymptotically unchanged. At $A=\e$ the count is
exactly the number of integers with Hooley's $\Delta(n)=1$, where
$\Delta(n)=\max_u\#\{d\mid n:u<\log d\le u+1\}$.
No leading constant or uniformity for varying $A$ is asserted.

The distribution of typical spacings provides important context
\cite{RST,DA}. A distributional limit at a fixed normalized gap does
not by itself estimate a vanishing probability at a fixed
\emph{unnormalized} gap. The latter is what we need. We use no
conjecture on the typical order of $\Delta$ or on equal subset sums.

Keraitis's Proposition~2 and Sections~3--7 already use harmonic
support weights, a critical prime selection rate, a signed-sum
overlap estimate and a final large prime. In particular, these
ingredients have clear precedent. His Theorem~1 allows a smaller
factor of size $L^{o(1)}$. He controls resonance and exposure of a
successor, with an exponential moment of lost volume at the
critical rate. Here a finite polynomial tracks the unexposed intervals. We compare
its derivative to a spatial second moment coupled to penalties for the
walk maximum and endpoint. On the lower side we retain paths at the critical
rate with two simultaneous cost constraints.
The gain in both directions is the identification of
$T^{-3/2}$ up to constants.

\paragraph{Why three and why a walk?}
For a finite set of primes, each divisor of their product corresponds
to a subset of log primes. After common factors are cancelled, each
logarithmic ratio uses coefficients in $\{-1,0,1\}$. A nonzero
coefficient vector giving zero counts as a collision. With $k$ labels
there are $3^k$ possible words, including the zero word. Relative to a
logarithmic range of size $\e^s$, the log of this number minus $s$
is $gk-s$. A Poisson count of rate $b$ makes this expression centered.
Along the path we must avoid excessive crowding, and at the end we
must use enough labels to contribute substantial weight. The three
inverse square roots below come from the two ends of the path and
the concentration of its middle increment.

\section{Walk estimates}\label{walk}
Let $C_1,C_2,\ldots$ be independent Poisson counts of mean $b$.
Write $X_n=g\sum_{j=1}^n C_j-n$, including $X_0=0$.
For either sign of its unit increments, let $P_n(h)$ denote the
probability that all partial sums through step $n$ are at most $h$.

\begin{lemma}\label{barrier}
For $n\ge1$, $h\ge0$, one has $P_n(h)\le33(h+6)/\sqrt n$.
\end{lemma}
\begin{proof}
Write $p_k=\PP(\Pois(b)=k)$, $x_k=d(k-b)$ with $d=\pm g$.
For $0<t\le1/4$ set $K=b(\exp(td)-1-td)$, $D=\exp(-K)$ and
$r_k=p_k\exp(t(x_k-h-6))$. Then
$\sum r_k=\exp(-t(h+6))/D$ and $kr_k\le2r_{k-1}$ for $k\ge1$.
Define $c_0=0$ and $c_{k+1}=4tr_k\one_{\{x_k>h\}}$.
On exit, $x_k>h$, the elementary exponential inequality gives
\[
 r_k-p_k+c_{k+1}\le t(x_k-h-2)r_k\le c_k.
\]
Indeed $x_k\le h+2$ for $k=0$ or a preceding nonexit. Otherwise use
$x_k-h-2\le2k$ and the recurrence. On nonexit $c_{k+1}=0$.
Telescoping gives $\sum_{x_k>h}(r_k-p_k)\le0$.

Inductively $P_n(h)(1-D^n)\le1-\exp(-t(h+6))$. The base case is
immediate. At step $n+1$ split $1-D^{n+1}=(1-D)+D(1-D^n)$.
Bounding the first contribution by $1-D$ and applying induction to
the second gives at most
\[
 1-D+D\sum_{x_k\le h}(p_k-r_k)
 \le 1-D+D\sum_k(p_k-r_k)=1-\e^{-t(h+6)}.
\]
Take $t=1/(4\sqrt n)$. Since $|td|\le1/2$,
$\e^{td}\ge1+td+(td)^2/4$ and $K\ge t^2/8$. Thus
$1-D^n\ge1/129$. The result follows from $1-\e^{-v}\le v$ for $v\ge0$.
\end{proof}

For either sign, an endpoint in a fixed-length interval costs
$O((1+n)^{-1/2})$, uniformly in location, by the maximal Poisson
atom and Stirling's bounds. In particular for fixed $H\ge0$ and
fixed $B>0$, and $v\ge0$,
\begin{equation}\label{local}
 \PP\left(\max_{i\le n}(\pm X_i)\le H,\quad
                  |\pm X_n+v|\le B\right)
 \ll_{H,B} (1+v)(n+1)^{-3/2}.
\end{equation}
Here and below the same sign is used throughout an event.
Use the first and last $\floor{n/3}$ steps. The first must stay
below $H$. Reversing and negating the last gives a walk below
$H+v+B$. After conditioning on those two independent blocks, the
middle must land in a translate of the specified interval.
Lemma~\ref{barrier} gives the claim, enlarging the constant for $n<3$.

\begin{lemma}\label{paths}
Write $S_i=X_i$ for $1\le i\le n$,
and $S_0=0$. For an absolute $K_0$ the following simultaneous event
has probability $\gg n^{-3/2}$.
\begin{align}
 \max_{i\le n}S_i\le0,\qquad -g<S_n\le0, \label{strip}\\
 \sum_{j=1}^n\e^{S_j}\le K_0,\qquad
 \sum_{j=1}^n\e^{j-n} C_j\le K_0 . \label{cost}
\end{align}
\end{lemma}
\begin{proof}
The strip fixes the total count at $\floor{bn}$, with probability
$\asymp n^{-1/2}$ by Stirling. Conditional on this total, cyclic shifts
are equally distributed. At least one works, starting just after a
maximum among $S_0,\ldots,S_{n-1}$, since the total increment is
nonpositive. Thus the event $B_n$ in \eqref{strip} has probability
$\gg n^{-3/2}$.

If $-v-1<S_j\le-v$, $v$ a nonnegative integer, the reversed, negated
suffix $S_{n-i}-S_n$ has maximum at most $g$ and ends between
$-v-1$ and $g-v$. These relaxed suffix conditions depend only on
the suffix increments. Applying \eqref{local} independently at each
end gives
\[
 \E[\e^{S_j}\one_{B_n}]\ll
 \sum_{v\ge0}\frac{\e^{-v}(1+v)^2}{((j+1)(n-j+1))^{3/2}}.
\]
The sum over $j$ is $O(n^{-3/2})$ by splitting at $n/2$.
For the second cost, shifting one Poisson count gives
$\E[C_j\one_{B_n}(C)]=b\PP(C+e_j\in B_n)$, where $e_j$ is the
$j$th unit vector. Removing that mark leaves a nonpositive path
ending in $(-2g,-g]$, so \eqref{local} bounds this expectation by
$O(n^{-3/2})$ uniformly in $j$. The weights $\e^{j-n}$ have bounded
sum. Markov's inequality on the sum of the costs proves the lemma.
The second condition in \eqref{cost} is essential to this argument.
All $\floor{bn}$ arrivals could otherwise occur in the last bin.
\end{proof}

\section{The finite interval estimate}
For labels $y_1,\ldots,y_m$, call the configuration $w$-separated if
the $2^m$ labelled subset sums are pairwise at distance at least $w$.
Multiplicity matters. Two equal sums coming from different subsets
violate the condition.

\begin{lemma}[Disjoint intervals]\label{boxes}
Let $(a_i,b_i]\subset[1,L]$ be finitely many disjoint intervals.
Suppose that for each index set $S$ in a family $\mathcal F$, every
choice $y_i\in(a_i,b_i]$ for $i\in S$ is $w$-separated. Then
\[
 \sum_{S\in\mathcal F}\prod_{i\in S}\frac{b_i-a_i}{b_i}
       \ll_w L^{1-\beta}(\log L)^{-3/2}.
\]
\end{lemma}

Here $w>0$ is fixed, and $1\le a_i<b_i\le L$. We prove the lemma
by comparing two functions of log scale. One is a finite polynomial
in the unexposed interval weights. The other depends on the occupied
region of signed sums. Their right slopes can be compared by
averaging over \emph{one} uniform label at each scale.

\subsection{Interpolating a discrete walk}
Take $\delta=10^{-3}$, $Q=\exp(2\delta g)\le1.003$, $c=2/5$.
For remaining integer time $n$, position $y$ and previous maximum
$m$, put
\[
 H_n(y,m)=
 \E\exp\left(-\delta\max\{0,m,y+X_0,\ldots,y+X_n\}
              -\delta|y+X_n|\right).
\]
This is a recursion. At a unit step with count $k$ replace $y$ by
$y+gk-1$ and $m$ by $\max(0,m,y)$. The terminal rule is the
display at $n=0$.

\begin{lemma}\label{decay}
One has $H_n(0,0)\ll (1+n)^{-3/2}$.
\end{lemma}
\begin{proof}
For $n\ge3$ put the maximum in $[i,i+1)$ and the absolute endpoint
in $[j,j+1)$, $i,j\ge0$ integers. The first $\floor{n/3}$ steps
stay below $i+1$. The last $\floor{n/3}$ steps, reversed and
negated, stay below $i+j+2$. The remaining increment must land in at
most two intervals of length one. The independent-block argument for
\eqref{local} gives probability $\ll(i+7)(i+j+8)n^{-3/2}$. Sum with
the weight $\exp(-\delta(i+j))$. For $n<3$ use $H_n\le1$.
\end{proof}

For real remaining time $s=n+v$, $n\ge0$ an integer and
$0\le v\le1$, put $p_\lambda(k)=\exp(-\lambda)\lambda^k/k!$ and
\begin{equation}\label{chunk}
 f(s,y)=\sum_{k\ge0}p_{bv}(k)
          H_n(y+gk-v,\max(0,y)).
\end{equation}
This inserts a single fractional step and keeps the initial height
in the maximum. At $v=1$ the recursion gives exactly the expression
for $(n+1,0)$, so this definition agrees across integer times.
It involves only independent counts. In particular
$f(0,y)=\exp(-\delta\max(0,y)-\delta|y|)$.

Here are the properties needed below. First, $f$ is positive and
jointly continuous. Use induction for $H_n$ and the summable bound
$p_{bv}(k)\le\e^b p_b(k)$ in \eqref{chunk}. A shift from $y$ to $z$
changes each penalty argument by at most $|y-z|$. Thus
\[
 |\log f(s,y)-\log f(s,z)|\le 2\delta |y-z|.
\]
Replacing $v$ by $1$ in the position inside $H_n$ changes both
arguments of the penalties by at most one. Consequently
$f(n+v,0)\le \e^{b+2\delta}H_{n+1}(0,0)$ and, for every fixed $y$,
\begin{equation}\label{test}
 f(s,y)\ll_y (1+s)^{-3/2}.
\end{equation}

Next take $s>0$ and represent it with $0<v\le1$, including $v=1$
at integral $s$. For $0<h\le v$ the binomial expansion gives
\[
 p_{bv}(k)\ge \e^{-bh}p_{b(v-h)}(k)
                +bh\e^{-bh}p_{b(v-h)}(k-1),
\]
where negative counts have zero mass. These two terms keep zero or
one count in the first $h$. In the first case replacing the initial
height $y$ by $y-h$ in the maximum loses at most $h$ when $y\ge0$
and nothing when $y<0$. In the second case the new initial height is
$y-h+g$, so the loss is again at most $h$. The subsequent positions,
including the endpoint, agree in each comparison. Writing
$F=f(s,y)$, $F_g=f(s,y+g)$ and $\eta=\delta\one_{\{y\ge0\}}$ gives
\[
 F\ge \e^{-\eta h}\e^{-bh}f(s-h,y-h)
       +bh\e^{-bh-\delta h}f(s-h,y-h+g).
\]
By continuity, for $s>0$,
\begin{equation}\label{envelope}
 \limsup_{h\downarrow0}
 \frac{\e^{-bh} f(s-h,y-h)-F}{h}
 \le\eta F-b F_g .
\end{equation}
The one-sided inequality is enough for the comparison.

\subsection{The effect of one label}
Fix a $w$-separated configuration. At log scale $\tau=\log t$,
$1\le t\le L$, test a label $z$ drawn uniformly in $[0,t]$. Put
$r_0=w/2$. Let $Z$ be the union of closed intervals of radius $r_0$
about all signed sums with coefficients in $\{-1,0,1\}$ of the
fixed labels. For the empty configuration $Z=[-r_0,r_0]$. Since the
family of signed sums is symmetric, the same averages are obtained
with a uniform draw on $[-t,t]$ followed by absolute value. This is
the convention in the formal proof.

A hit $z\in Z$ prevents the extended configuration from being
$w$-separated. Indeed the old signed sum is the difference of two
subset sums. Adding the new label to one side produces two distinct
labelled subsets at distance at most $r_0$. For every label define
the updated region
\[
 Z'=Z\cup(Z+z)\cup(Z-z).
\]
This identity holds because the new coefficient can have any of
the three signs, including zero.
Define $W=|Z|$, $M=\int_Z x^2\dd x$, $U=W/t$, $V=M/t^3$ and denote
the conditional hit probability by $H$. Symmetry and
$|Z\setminus[-t,t]|\le M/t^2$ give $2H\ge U-V$. Also
$V\ge U^3/12$, by moving all length outside the centered interval of
length $W$ into its holes.

The two estimates we need for one additional label are
\begin{equation}\label{geometry}
 1\le r=W'/W\le3,\qquad
 \E(3-r)\le\tfrac54 U,\qquad \E V'\le3V+\tfrac23 U .
\end{equation}
Indeed with $K(v)=|Z\cap(Z+v)|$, Fubini gives
$\int_0^\infty K(v)\dd v=W^2/2$. The overlap lost from the three
copies is at most $2K(z)+K(2z)$. Average over $[0,t]$ to get the
middle estimate. Integrating the second moment over the copies
with multiplicity gives $3M+2z^2W$ and proves the last estimate.

\subsection{An upper bound on the right slope}
Put $s=\log L-\tau$, $y=\log U$, and define
\[
 D(\tau,Z)=\e^{-b\tau}W^{-a}(1+cV)f(s,y).
\]
For a hit, charge zero. For a nonhit charge $D(\tau,Z')$, even
if separation fails. Denote this nonnegative random charge by $J$.
All quantities are measurable since the updated region is a finite
union of intervals with endpoints continuous in the proposed mark.
For fixed $Z$ and $t$ the charge is bounded since $W'\ge W>0$ and
all translated sets lie in a common bounded interval.

We prove
\begin{equation}\label{drift}
 D^+_\tau D(\tau,Z)\le-\E J,\qquad 0\le\tau<\log L,
\end{equation}
with $D^+_\tau$ the upper right derivative at fixed $Z$. Write
$j_*=\E J/(\e^{-b\tau}W^{-a})$.
On $1\le r\le3$,
\[
 r^{-a} f(s,y+\log r)/F_g\le Qr^{-a-2\delta}
                  \le b+\half(Q-b)(3-r).
\]
The last inequality follows from convexity and $3^{-a}=b$. Subtract at
least $b$ for each hit in the constant term. Use just $Q$
on the moment term. Equation~\eqref{geometry} now gives
\[
 j_*/F_g\le b+\tfrac58(Q-b)U-bH+cQ(3V+\tfrac23U).
\]
At fixed $Z$, advancing time by $h$ multiplies $V$ by
$\e^{-3h}$ and decreases $y$ and $s$ by $h$. By \eqref{envelope}
the upper right derivative plus $\E J$, in these same units, is at most
\[
 -3cVF+(1+cV)(\eta F-bF_g)+j_*.
\]
Using $Q^{-1}\le F/F_g\le Q$, division by $F_g$ gives at most
\[
 \left[\tfrac58(Q-b)+\tfrac23cQ\right]U-bH
 -c(b+3/Q-3Q)V+\delta Q\one_{\{U\ge1\}}(1+cV).
\]
The coefficient in brackets is at most $0.334$, and
$c(b+3/Q-3Q)\ge0.352$, using $b\ge0.9$. The last term is at most
$0.002(U+V)$. Finally $bH+0.35V\ge0.35U$. Thus the slope is
nonpositive, without any independence assumption between overlap
and killing.

At $\tau=\log L$ the value multiplied by $L^{1-b-a}$ is
\[
 U^{-a}(1+cV)\exp(-\delta(\log U)_+-\delta|\log U|)\ge 1/30.
\]
For $U\le1$ use $a>\delta$. Otherwise use $V\ge U^3/12$ and
$a+2\delta<3$. For the empty configuration at $\tau=0$ the value
is $O_w((\log L)^{-3/2})$ by \eqref{test}. Thus the normalized test
\[
 B(\tau,Z)=30\e L^{1-\beta}D(\tau,Z)
\]
has terminal value at least $\e$, and its initial value for the
empty configuration has exactly the required upper bound.

\subsection{A finite polynomial for the unused intervals}
\begin{proof}[Proof of Lemma~\ref{boxes}]
For each interval put $\ell_i=b_i-a_i$ and
\[
 q_i(\tau)=\ell_i\min\{1/b_i,\e^{-\tau}\},\qquad
 G_{\mathcal F}(\tau)=\sum_{S\in\mathcal F}\prod_{i\in S}q_i(\tau).
\]
The initial value is the left side of the lemma. The terminal
value is bounded by $\prod_i(1+\ell_i/L)\le\e$, since the intervals
are disjoint. Let $\mathcal F_i$ consist of the sets in $\mathcal F$
containing $i$, with $i$ erased. The product rule gives the exact
right derivative
\begin{equation}\label{polynomial}
 G'_{\mathcal F,+}(\tau)=
 -\sum_{i:\,b_i\le\e^\tau}\ell_i\e^{-\tau}G_{\mathcal F_i}(\tau).
\end{equation}
At the switching point $b_i=\e^\tau$ we use the declining branch.

We claim $B(\tau,Z)\ge G_{\mathcal F}(\tau)$ at all times for
any fixed separated configuration for which every completion in
$\mathcal F$ preserves separation for all representatives. Induct
on the number of unused intervals. The empty family is immediate.
For every index in \eqref{polynomial} the entire interval is
exposed to the uniform label at that scale. If $\mathcal F_i$ is
nonempty, every representative in that interval can be extended to
a separated configuration. It is therefore a nonhit, and induction
on the remaining intervals bounds its normalized charge below by
$G_{\mathcal F_i}(\tau)$. For an empty child use nonnegativity.
The probability of that interval is $\ell_i\e^{-\tau}$.
Equations~\eqref{drift} and~\eqref{polynomial} show that the upper
right derivative of $B-G_{\mathcal F}$ is nonpositive. This argument
also covers zero unused intervals, for which the sum is empty.

The difference is continuous, hence nonincreasing. Indeed, after
subtracting any positive linear slope a rise would force a minimum
before the right endpoint with nonnegative upper right derivative.
The terminal comparison proves the claim at every earlier time.
Apply it to the empty configuration at time zero.
\end{proof}

\section{Upper bound for integers}\label{upper}
Take an integer cutoff $x=N$, $d=\log A$, and write $H_A(N)$ for
the sum of $1/n$ over integers counted by $R_A(N)$. Passing from
counting to harmonic weight has two advantages. We can bound the
cost of repeated prime factors, and each large prime can be replaced
by a short interval of comparable weight.

\subsection{Prime supports}
The property defining $R_A$ passes to divisors. For its members
write $\log n=\sum_{q\mid n}\Lambda(q)$, where $\Lambda$ is the
von Mangoldt function. Mapping $(n,q)$ to $(n/q,q)$ and using
$\psi(u)=\sum_{q\le u}\Lambda(q)\le(\log4+4)u$ gives
\[
 \sum_n\log n\le\sum_m\psi(N/m)\le(\log4+4)NH_A(N).
\]
Both sums over $n,m$ here run over the exceptional set. Adding
$\log(N/n)\le N/n$ for each $n$ gives
\begin{equation}\label{uppercount}
 R_A(N)L\le(\log4+5)NH_A(N).
\end{equation}
For a prime set $S$ let $h(S)$ be the sum of $1/n$ over exceptional
integers $n\le N$ with prime support \emph{exactly} $S$. For $p\in S$, division by $p$ is injective and
gives either the same support or $S\setminus\{p\}$. Thus
\[
 ph(S)\le h(S)+h(S\setminus\{p\}),\qquad
 h(S)\le\prod_{p\in S}\lambda_p,\quad \lambda_p=(p-1)^{-1}.
\]
Whenever $h(S)>0$, the labels $\log p$ for $p\in S$ are
$d$-separated, by unique factorization. A fixed initial set of primes
can now be ignored at a cost of at most $\prod(1+\lambda_p)$ over
that set. The remaining labels are still separated.

\subsection{Intervals supplied by the jumps of \texorpdfstring{$\psi$}{psi}}
By the classical prime number theorem with remainder
\cite{PNT}, for all sufficiently large integers $m$ we have
$|\psi(m)-m|\le m/(\log m)^2$. For each sufficiently large prime
$p\le N$ take
\[
 (a_p,b_p]=(\log\psi(p-1),\log\psi(p)],\qquad t_p=\log p .
\]
These intervals are disjoint and ordered because $\psi$ is
nondecreasing with jump $t_p$ at $p$. Put $\epsilon_p=t_p^{-2}$.
For $t_p\ge256$ the estimate at $p$ gives
\[
 p(1-2\epsilon_p)\le\psi(p)-t_p=\psi(p-1)
       <\psi(p)\le p(1+\epsilon_p).
\]
It follows that $t_p-4\epsilon_p\le a_p<b_p\le t_p+\epsilon_p$.
In particular the intervals lie in $[1,2L]$. Further,
\[
 t_p\le (b_p-a_p)\psi(p),\qquad
 \lambda_p\le \exp(8\epsilon_p)\frac{b_p-a_p}{b_p}.
\]
Indeed, the first bound follows by integrating $1/u$ over the jump,
and each of $\psi(p)/(p-1)$ and $b_p/t_p$ is at most
$\exp(4\epsilon_p)$.

The displacement is summable \emph{on each admissible support}.
Discard small primes once and for all so that the preceding
estimates apply and $t_p\ge Y=d+32/d^2$. Consecutive $t_p$ on
a separated support differ by at least $d$. Since
$1/y^2\le 2/(dy)-2/(d(y+d))$ for $y\ge d$,
\[
 \sum_{p\in S}\epsilon_p\le 2/(dY)\le d/16.
\]
Moving each $t_p$ anywhere in its interval thus moves every subset
sum by at most $d/4$. All resulting configurations are
$d/2$-separated. The product of the weight losses is at most
$\exp(d/2)$. Lemma~\ref{boxes} at $2L$ gives
\[
 H_A(N)\ll_A L^{1-\beta} T^{-3/2}.
\]
Equation~\eqref{uppercount} proves the upper bound. This argument
uses only the individual spacing of the large log primes to control
the total error of the interval replacement.

\section{Lower bound by prime extensions}\label{lower}
We construct many different squarefree products $m\le N^{1/4}$
with $d$-separated log primes, then append one large prime.

\subsection{Reciprocal weight in a bin}
Use primes in a bin $\e^t<\log p\le\e^{t+1}$. For $t\ge1$ their
total reciprocal weight is at least $1-O(\e^{-t})$. The part where
$|\log p-z|<d$ has weight $O_A(\e^{-t})$ uniformly for real $z$.

Here are details. The elementary first Mertens estimate
$D(y)=\sum_{p\le y}(\log p)/p=\log y+O(1)$ follows by summing
$\log n$ up to $y$, expanding by $\Lambda$ and using
$\psi(y)=O(y)$ to drop floors at a cost $O(y)$. Stirling's bound
gives the main term and the contribution to the weighted sum from
prime powers of exponent at least two is bounded by
$\sum_{n\ge2}(\log n)/(n(n-1))<\infty$.
Partial summation against $1/\log y$ now gives
\[
 \sum_{u<p\le v}1/p=\log\log v-\log\log u+O(1/\log u)
 \qquad(2\le u\le v).
\]
For the short window instead bound its $D$-mass by $2d+O(1)$
and divide by $\e^t$. Endpoints cost at most a bounded amount of
$D$-mass.

\subsection{A count without replacement}
After $k$ successful selections, adding $\log p$ preserves
$d$-separation unless it is within distance $d$ of an old signed
sum. In fact only differences between an old subset and a translated
one need checking. This excludes a repeated prime too. By the bin
estimates, the remaining choices in that bin have reciprocal mass
at least $1-E$, where
\[
 E=C_A 3^k\e^{-t}.
\]
Weight a support by the reciprocal of its product. If it already
has $r$ primes in the current bin, the total weight of its family
of extensions, summed over all parents and counted only once per
child, is at least $(1-E)/(r+1)$ times the parent mass. Each child
can have at most $r+1$ parents, obtained by deleting a prime in that
bin.

Take the paths of Lemma~\ref{paths}. In bin $j$ use $t=J+j-1$ and
choose $C_j$ primes, where $J\ge1$ will be fixed. Summing the
geometric series of losses within each bin gives
\[
 \sum_{\text{steps}} E
 \le C_A\e^{1-J}\sum_{j=1}^n\e^{S_j}\le C_A\e^{1-J} K_0.
\]
Choose $J$ to make this at most $1/2$. Multiplying the bounds and
using $\prod(1-E)\ge1-\sum E$, each path gives harmonic mass at
least $1/(2\prod C_j!)$. Also every product on this path satisfies
\[
 \log m\le \e^{J+n}\sum_{j=1}^n \e^{j-n}C_j
 \le K_0\e^{J+n}\le L/4
\]
on choosing $n=\floor{T-J-4K_0}$, for large $N$ and $K_0\ge1$.

Distinct supports and distinct paths yield different products since
the bins are disjoint and prime factorization recovers all counts.
For a fixed path with $k=\sum C_j\ge bn-1$ the probability in
Lemma~\ref{paths} times $\prod C_j!$ is
\[
 \e^{-bn}b^k\le g\,\e^{-(1-\beta)n}.
\]
Summing over the paths gives a family $\mathcal M$ of exceptional
products with
\[
 \sum_{m\in\mathcal M}1/m\gg_A
 \e^{(1-\beta)n}n^{-3/2}\gg_A L^{1-\beta}T^{-3/2}.
\]

\subsection{The final prime}
Append any prime $Am<p\le N/m$. With $z=N/m$ the elementary
Chebyshev lower bound $\pi(z)\log z\ge z/2$ for sufficiently large
$z$ gives at least $N/(4mL)$ choices, since
$AmL\le N/(4m)$ uniformly for $m\le N^{1/4}$ once $N$ is large.
The two copies of the divisor set are separated by a factor greater
than $A$, and the largest prime recovers $p$ uniquely. Summation
over $\mathcal M$ proves the lower bound of Theorem~\ref{thm}.
\hfill$\square$

\section*{Verification and provenance}
The Lean theorem \code{StefPrime.upper_verified} gives the upper
bound at integer cutoffs for every fixed $A>1$. For the discrete walk,
round the sum of the nonnegative maximum and the absolute endpoint up
to $h$. At most $2h+1$ endpoint counts are possible. The three-block
estimate bounds each probability by $150000(h+6)^2 n^{-3/2}$ for
$n\ge6$. Summing with weight $\exp((1-h)/1000)$ proves
\code{StefGrid.decay_verified}. The omitted tail of paths above a
cutoff $H$ contributes at most $\exp(-H/1000)$.

For the lower bound, \code{StefPrime.ballot_verified} uses finite
paths, cyclic rotation and removal of a single mark. To bound the
first cost in Lemma~\ref{paths}, the code splits a path at $j$.
On the strip, the first segment has maximum zero. The second, recentered
at zero, has maximum at most $-S_j$ and absolute endpoint at most
$g-S_j$. Hence $\exp(S_j)$ is bounded by $\e$ times the product of
the two walk penalties in Lemma~\ref{decay}. Summing gives the same
convergent convolution as in the paper.

The Lean 4.35.0 theorem \code{StefPrime.matching_order} proves
Theorem~\ref{thm} at real cutoffs, with both endpoint conventions,
and the divisor-window result for every fixed positive width.
The arithmetic uses the formal strong prime number theorem from
PNT+ \cite{PNT}. The final implication has only the standard axioms
of propositional extensionality, classical choice and quotient
soundness. We make no historical priority claim.

Multiple instances of OpenAI Codex (GPT-6.3 Astra) developed the
arguments, examined one another's work, wrote the formal proofs and
drafted the manuscript. Scott Leibrand initiated and directed the
research, coordinated the work and set the verification and
publication requirements. The mathematical work was performed by
the AI systems. Automated reviews do not constitute human peer review. Text CC BY 4.0. Code Apache 2.0.

\end{document}